\documentclass[11pt,reqno]{amsart}
\usepackage{amsmath,amssymb,amsthm}
\usepackage{booktabs}
\usepackage{tikz}
\usepackage{url}
\usepackage[hidelinks]{hyperref}
\hypersetup{pdftitle={Affine permutations avoiding 3412 or 4123: proof of conjectures of Crites, Woodhouse and Zizyte},
  pdfauthor={Dylan Ireland}}

\calclayout
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\newtheorem{conjecture}[theorem]{Conjecture}
\numberwithin{equation}{section}

\newcommand{\ZZ}{\mathbb Z}
\newcommand{\aff}{\widetilde S_n}
\newcommand{\eaff}{\widehat S_n}
\newcommand{\WW}{\mathcal W_n}
\newcommand{\XX}{\mathcal X_n}
\newcommand{\inc}{\operatorname{inc}}
\newcommand{\NW}{\mathrm{NW}}
\newcommand{\SE}{\mathrm{SE}}
\newcommand{\Fout}{F_{\mathrm{out}}}
\newcommand{\Fin}{F_{\mathrm{in}}}
\newcommand{\Wout}{W_{\mathrm{out}}}
\newcommand{\Win}{W_{\mathrm{in}}}
\newcommand{\file}[1]{\texttt{#1}}

\tikzset{
  affpath/.style={line width=1.5pt},
  affone/.style={line width=0.5pt},
  afftwo/.style={line width=0.5pt,double,double distance=1.2pt},
  affdot/.style={circle,draw=black,fill=black,inner sep=0pt,minimum size=4.2pt},
  affopen/.style={circle,draw=black,fill=white,inner sep=0pt,minimum size=4.2pt},
  affcorner/.style={rectangle,draw=black,fill=black,inner sep=0pt,minimum size=4.4pt}
}

\title[Affine permutations avoiding 3412 or 4123]{Affine permutations avoiding 3412 or 4123:\\ proof of conjectures of Crites,
Woodhouse and Zizyte}
\author{Dylan Ireland}
\date{December 2026}

\begin{document}

\begin{abstract}
An affine permutation of period $n$ is a bijection $w$ of the integers with $w(q+n)=w(q)+n$ for all $q$ and
$w(1)+\dots+w(n)=n(n+1)/2$. We prove two conjectures of 2010. Crites conjectured that
$\frac13\sum_l\binom nl^2\binom{2l}l$ of them avoid the pattern $3412$, and that equally many avoid $4123$. Woodhouse
and Zizyte conjectured more generally that each pattern $(j+1)\cdots(j+i)\,1\cdots j$ with $i+j=k+1$ is avoided by
$\frac1k\sum\bigl(n!/(a_1!\cdots a_k!)\bigr)^2$ affine permutations of period $n$, where the sum is over
$a_1+\dots+a_k=n$. The proof is a bijection to the pairs of words of length $n$ over $k$ letters that are
rearrangements of each other and in which the last letter of the second word is prescribed. It cuts the diagram of $w$
along a periodic lattice path and labels the steps of the path by Fomin's local rules for the Robinson-Schensted
correspondence. Since Madras and Troyka settled the pattern $3142$, all patterns of length $4$ are now counted. Their
conjecture on the growth rate of bounded affine permutations follows for the patterns above. For ordinary permutations
the corresponding numbers are given by Gessel's determinant of Bessel functions; here the product of its diagonal
entries takes its place.
\end{abstract}

\maketitle

\section{Introduction}

\subsection{Affine permutations and patterns}

Let $n\ge1$. An \emph{affine permutation} of period $n$ is a bijection $w:\ZZ\to\ZZ$ with
\begin{equation}\label{eq:affine}
  w(q+n)=w(q)+n\quad\text{for all }q\in\ZZ,\qquad w(1)+w(2)+\dots+w(n)=\frac{n(n+1)}2 .
\end{equation}
It is determined by its \emph{window} $[w(1),w(2),\dots,w(n)]$. The affine permutations of period $n$ form a group $\aff$
under composition, the affine symmetric group, which is the affine Weyl group of type $A_{n-1}$ \cite{BB}.

Let $p=p_1p_2\cdots p_m$ be a permutation of $1,2,\dots,m$, written as a word. An affine permutation $w$ \emph{contains}
the pattern $p$ if there are integers $q_1<q_2<\dots<q_m$ such that the numbers $w(q_1),w(q_2),\dots,w(q_m)$ are in the
same relative order as $p_1,p_2,\dots,p_m$. Otherwise $w$ \emph{avoids} $p$. The integers $q_1,\dots,q_m$ need not lie
between $1$ and $n$. Let $f_n^p$ be the number of affine permutations of period $n$ that avoid $p$. For example, the affine
permutation $[0,6,1,3]$ of period $4$ has the values
$\dots,-4,2,-3,-1,\ 0,6,1,3,\ 4,10,5,7,\dots$. It contains the pattern $312$, for instance in the entries $6,1,3$, and we shall
see in Section~\ref{sec:path} that it avoids $3412$.

\subsection{The conjectures}

Crites \cite{Crites} introduced the numbers $f_n^p$ in 2010 and proved for $n\ge2$ that $f_n^p$ is finite if and only if
$p$ avoids $321$ \cite[Theorem 1]{Crites}. For the patterns of length $3$ the result is
$f_n^{231}=f_n^{312}=\binom{2n-1}n$, $f_n^{132}=f_n^{213}=1$ and $f_n^{123}=0$ \cite[Theorem 7]{Crites}. Of the $24$ patterns
of length $4$, ten contain $321$, and nine others can be reduced to shorter patterns \cite[Theorem 10]{Crites}. Since $w$
avoids $p$ if and only if the inverse $w^{-1}$ avoids $p^{-1}$, three cases are left: $3142$ (with the inverse $2413$), $4123$
(with the inverse $2341$) and $3412$.

\begin{conjecture}[Crites {\cite[Conjecture 1]{Crites}}]\label{conj:Crites}
We have
\begin{align}
  f_n^{3142}&=\sum_{l=0}^{n-1}\frac{n-l}n\binom{n-1+l}l2^l,\label{eq:conj1}\\
  f_n^{3412}=f_n^{4123}&=\frac13\sum_{l=0}^n\binom nl^2\binom{2l}l.\label{eq:conj2}
\end{align}
\end{conjecture}

For $k\ge1$ and $n\ge0$ let
\begin{equation}\label{eq:M}
  M_k(n)=\sum_{a_1+a_2+\dots+a_k=n}\Bigl(\frac{n!}{a_1!\,a_2!\cdots a_k!}\Bigr)^2,
\end{equation}
where $a_1,\dots,a_k$ run through the nonnegative integers with sum $n$. The \emph{content} of a word says how often each
letter occurs in it. So two words have the same content if and only if they are rearrangements of each other, and $M_k(n)$
is the number of pairs of words of length $n$ over an alphabet of $k$ letters that have the same content. We have
$M_2(n)=\sum_a\binom na^2=\binom{2n}n$. For $k=3$ let $l$ be the number of letters different from the third one. Their places
can be chosen in $\binom nl$ ways in each of the two words, so $M_3(n)=\sum_l\binom nl^2M_2(l)$, and the right side of
\eqref{eq:conj2} is $M_3(n)/3$. This was noted by Woodhouse and Zizyte \cite[Proposition 5.3]{WZ} in the report on their
summer project of 2010 at the University of Washington. Near its end the report states the following conjecture, which contains
\eqref{eq:conj2}, and calls a general combinatorial proof highly desirable.

\begin{conjecture}[Woodhouse and Zizyte {\cite[Conjecture 5.6]{WZ}}]\label{conj:WZ}
Let $i,j\ge1$ and $k=i+j-1$. The number of affine permutations of period $n$ that avoid the pattern
\[
  \pi(i,j)=(j+1)(j+2)\cdots(j+i)\,1\,2\cdots j
\]
is $M_k(n)/k$.
\end{conjecture}

The patterns $\pi(i,j)$ with $i+j=k+1$ are the $k$ rotations of the word $12\cdots(k+1)$ that are different from this word
itself. For $k=2$ they are $312$ and $231$, and Conjecture~\ref{conj:WZ} is the result of Crites, because
$M_2(n)/2=\binom{2n-1}n$. For $k=3$ they are $4123$, $3412$ and $2341$. Woodhouse and Zizyte checked the conjecture for
$k=3$ and $k=4$ and small $n$. In this paper we prove it for all $k$ and $n$.

\subsection{Related work}

The formula \eqref{eq:conj1} was proved by Madras and Troyka \cite[Corollary 34]{MT1} in 2020. All affine permutations that avoid
$3142$ are decomposable, that is, up to a shift they are direct sums of infinitely many copies of one finite permutation, and
these can be counted if one knows how many ordinary permutations of every length avoid the pattern
\cite[Theorems 12 and 29]{MT1}. This way is closed for $3412$, as they point out in \cite[Remark 30]{MT1}, and also for $4123$:
the affine permutation $[-1,4]$ avoids both patterns, and it is not decomposable. In a second paper \cite{MT2} they determined the
asymptotic number of the affine permutations with $|w(q)-q|<n$ for all $q$ that avoid a decreasing pattern.

Ehrenborg, Kitaev and Steingr\'imsson \cite[Theorem 4.2]{EKS} refined the count for $312$ by the number of places at which all
earlier values are smaller than all later ones. Jones \cite{Jones} showed that for fixed $n$ and $p$ the generating function by
length of the affine permutations of period $n$ that avoid $p$ is rational. Barkley and Defant \cite{BD} and Li \cite{Li} study
pattern avoidance for translation-invariant total orders of $\ZZ$. The affine permutations correspond to those orders in which
$a$ comes before $a+n$ for all $a$ and only finitely many integers lie between any two. Li counts the orders, and on the way
also the affine permutations, that avoid two patterns at the same time, one of length $3$ and one of length $3$ or $4$, but does
not treat single patterns of length $4$.

\subsection{Results}

We prove Conjecture~\ref{conj:WZ} by an explicit bijection. Let $\WW$ be the set of all pairs $(U,V)$ of words of length $n$
over the infinite alphabet $\{0,1,2,\dots\}$ such that $U$ and $V$ have the same content and the last letter of $V$ is $0$.

\begin{theorem}\label{thm:main}
Let $n\ge1$. For every $i\ge1$ there is a bijection $\Phi_i:\aff\to\WW$ with the following property for all $j\ge1$: an
affine permutation $w\in\aff$ avoids the pattern $\pi(i,j)$ if and only if no letter in the words of $\Phi_i(w)$ is greater
than $i+j-2$.
\end{theorem}

\begin{corollary}\label{cor:count}
The conjecture of Woodhouse and Zizyte is true: for all $i,j,n\ge1$ and $k=i+j-1$ we have $f_n^{\pi(i,j)}=M_k(n)/k$. In
particular, \eqref{eq:conj2} is true, and together with \cite{MT1} this proves the conjecture of Crites.
\end{corollary}

\begin{proof}
By Theorem~\ref{thm:main}, $f_n^{\pi(i,j)}$ is the number of pairs $(U,V)$ of words of length $n$ over the $k$ letters
$0,1,\dots,k-1$ that have the same content and for which $V$ ends with $0$. If we exchange the letters $0$ and $x$ in both
words, the contents remain equal. So the number of pairs in which $V$ ends with $x$ is the same for all $k$ letters $x$.
Since there are $M_k(n)$ pairs with the same content, it is $M_k(n)/k$. For $k=3$ this is \eqref{eq:conj2}, as we saw above.
\end{proof}

Together with the results of Crites and of Madras and Troyka, the numbers $f_n^p$ are now known for all patterns $p$ of
length $4$. Table~\ref{tab:numbers} contains some values for the patterns $\pi(i,j)$.

\begin{table}[ht]
\centering
\begin{tabular}{llrrrrrrr}
\toprule
 & & $n=1$ & $2$ & $3$ & $4$ & $5$ & $6$ & $7$\\
\midrule
$k=2$ & $M_2(n)/2$ & 1 & 3 & 10 & 35 & 126 & 462 & 1716\\
 & $u_2(n)$ & 1 & 2 & 5 & 14 & 42 & 132 & 429\\
\midrule
$k=3$ & $M_3(n)/3$ & 1 & 5 & 31 & 213 & 1551 & 11723 & 90945\\
 & $u_3(n)$ & 1 & 2 & 6 & 23 & 103 & 513 & 2761\\
\midrule
$k=4$ & $M_4(n)/4$ & 1 & 7 & 64 & 679 & 7876 & 96784 & 1237888\\
 & $u_4(n)$ & 1 & 2 & 6 & 24 & 119 & 694 & 4582\\
\bottomrule
\end{tabular}
\caption{The number $M_k(n)/k$ of affine permutations of period $n$ and the number $u_k(n)$ of ordinary permutations of
$1,\dots,n$ that avoid a pattern $\pi(i,j)$ with $i+j=k+1$.}
\label{tab:numbers}
\end{table}

\subsection{Comparison with ordinary permutations}

Let $u_k(n)$ be the number of permutations of $1,2,\dots,n$ that avoid the identity $12\cdots(k+1)$. If $i+j=k+1$, then
$\pi(i,j)$ is also avoided by exactly $u_k(n)$ permutations of $1,2,\dots,n$. This follows from the theorem of Backelin, West
and Xin \cite[Theorem 2.1]{BWX} that $12\cdots t\,\sigma$ and $t\cdots21\,\sigma$ are avoided equally often for every
permutation $\sigma$ of $t+1,\dots,m$: read $\pi(i,j)$ backwards, apply the theorem to the first of the two decreasing blocks,
rotate the diagram by $180$ degrees and apply the theorem again. For affine permutations the identity plays a different role.
Every affine permutation contains it, since $w(1)<w(1+n)<w(1+2n)<\cdots$. The other rotations still behave alike.

By a theorem of Gessel \cite{Gessel} we have
\begin{equation}\label{eq:Gessel}
  \sum_{n\ge0}u_k(n)\frac{x^{2n}}{n!^2}=\det\bigl(I_{|r-s|}(2x)\bigr)_{1\le r,s\le k},\qquad
  I_m(2x)=\sum_{l\ge0}\frac{x^{2l+m}}{l!\,(l+m)!} .
\end{equation}
On the other hand, \eqref{eq:M} and Corollary~\ref{cor:count} give
\[
  1+k\sum_{n\ge1}f_n^{\pi(i,j)}\frac{x^{2n}}{n!^2}=\sum_{n\ge0}M_k(n)\frac{x^{2n}}{n!^2}=I_0(2x)^k ,
\]
the product of the diagonal entries of the matrix in \eqref{eq:Gessel}. In terms of words, $u_k(n)$ is by the
Robinson-Schensted correspondence the number of pairs $(U,V)$ of words of length $n$ over the letters $1,2,\dots,k$ with the same
content such that in every initial segment of $U$ and of $V$ the letter $l$ occurs at least as often as $l+1$, for $1\le l<k$. For
affine permutations this condition disappears, and only the last letter of $V$ is prescribed.

Richmond and Shallit \cite{RS} showed that $M_k(n)\sim k^{2n+k/2}(4\pi n)^{(1-k)/2}$ as $n\to\infty$ for every $k\ge2$, while
$u_k(n)$ is asymptotically equal to a constant times $k^{2n}n^{(1-k^2)/2}$ by a theorem of Regev \cite{Regev}. So the numbers
$f_n^{\pi(i,j)}$ and $u_k(n)$ have the same growth rate $k^2$, but their quotient grows like $n^{k(k-1)/2}$. This has a
consequence for a conjecture of Madras and Troyka \cite[Conjecture 7]{MT1}. Let $p$ be a pattern that is not a direct sum of
shorter patterns, let $b_n$ be the number of affine permutations of period $n$ that avoid $p$ and are \emph{bounded}, which means
$|w(q)-q|<n$ for all $q$, and let $s_n$ be the number of permutations of $1,\dots,n$ that avoid $p$. The conjecture says that
$b_n^{1/n}$ and $s_n^{1/n}$ have the same limit. They proved it for decreasing patterns in \cite{MT2} and for the increasing
oscillations, among them $3142$, in \cite{MT1}.

\begin{corollary}\label{cor:growth}
The conjecture of Madras and Troyka on bounded affine permutations is true for all patterns $\pi(i,j)$ with $i,j\ge1$. The
common limit is $(i+j-1)^2$.
\end{corollary}

\begin{proof}
Every permutation of $1,\dots,n$ is the window of a bounded affine permutation. If it avoids $\pi(i,j)$, then the affine
permutation does so, too, because $\pi(i,j)$ is not a direct sum. Hence $u_k(n)\le b_n\le f_n^{\pi(i,j)}$ for $p=\pi(i,j)$
and $k=i+j-1$, and the $n$th roots of both bounds tend to $k^2$.
\end{proof}

\subsection{The idea of the proof}

We draw $w$ as the set of points $(q,w(q))$ in the plane. An occurrence of $\pi(i,j)$ consists of an increasing chain of $i$
points and of an increasing chain of $j$ points to the right of them and below them. Let $Y$ be the set of all corners of
the unit grid that have an increasing chain of $i$ points on their upper left. Then $w$ avoids $\pi(i,j)$ if and only if no
corner in $Y$ has an increasing chain of $j$ points on its lower right. The set $Y$ is bounded by a periodic staircase, and a
periodic lattice path that touches $Y$ only at its extreme corners cuts $w$ into two parts. (For finite permutations Backelin,
West and Xin cut the diagram in a similar way, along the border of a Ferrers board, in the proof of
\cite[Proposition 2.3]{BWX}.) The path crosses every column and every row once. So every point of $w$ joins two steps of the
path, and each of the two parts is a periodic matching. The question is how many arcs cross each other in these matchings.

For finite matchings this is described by labels on the steps, see Chen, Deng, Du, Stanley and Yan \cite{CDDSY} and
Krattenthaler \cite{Kratt}. The periodic case is simpler: every labeling occurs for which the labels on the openers and on the
closers of a period are the same up to their order (Proposition~\ref{prop:labels}). This is why no determinant appears in the
end. The labels form the words $U$ and $V$. The extreme corners of $Y$ are the places where a certain largest label occurs
(Proposition~\ref{prop:path}), and this makes it possible to go back from the words to $w$.

The proof is self-contained and needs nothing from the theory of growth diagrams. The programs in Section~\ref{sec:programs} check
the statements for small $n$ and are not used in the proof.

\section{Periodic matchings and labels}\label{sec:labels}

\subsection{Types and matchings}

A \emph{type} consists of \emph{steps}, one for every integer $t$, and each step is either an \emph{opener} or a
\emph{closer}. It has a period $L\ge2$: the steps $t$ and $t+L$ are of the same kind for all $t$, and among $L$ consecutive
steps there are as many openers as closers. In this section, periodic means invariant under the translation by $L$. A
\emph{matching} of this type is a periodic set $F$ of pairs $(s,t)$, where $s$ is an opener, $t$ is a closer and $s<t$, such
that every step belongs to exactly one of the pairs. The pairs in $F$ are called \emph{arcs}. Up to translations there are
only $L/2$ arcs, so their lengths $t-s$ are bounded.

A \emph{chain} of size $r$ is a set of $r$ pairs $(s_1,t_1),\dots,(s_r,t_r)$ with $s_1<\dots<s_r$ and $t_1<\dots<t_r$. For a
set $X$ of pairs let $\inc(X)$ be the largest size of a chain in $X$, and $\inc(\emptyset)=0$. A \emph{place} is a number
$c\in\ZZ+\frac12$. It lies between two steps. For a set $X$ of pairs let
\[
  X(c)=\{(s,t)\in X:\ s<c<t\}
\]
be the set of its elements \emph{around} $c$. If $F$ is a matching, then $F(c)$ is finite. A chain of $r$ arcs around some
place is called an \emph{$r$-crossing}. It consists of arcs with $s_1<\dots<s_r<t_1<\dots<t_r$.

\subsection{Lines and labels}

We draw a type as a lattice path. An opener is a unit step to the right, a closer is a unit step upwards. So openers
correspond to columns and closers to rows of the grid, and a pair $(s,t)$ of an opener and a closer corresponds to a unit
square. This square lies above the path if and only if $s<t$. In this case we call it, and the pair, a \emph{cell}. A matching
is a periodic set of cells that has one element in every column and one in every row.

From every opener $s$ a line goes upwards. It passes the cells $(s,t)$ in the order of growing $t$. From every closer $t$ a
line goes to the left. It passes the cells $(s,t)$ in the order of falling $s$. Every line carries a \emph{label}, which is a
nonnegative integer and can change in the cells. If the line of $s$ arrives in the cell $(s,t)$ with the label $a$ and the
line of $t$ arrives there with the label $b$, then they leave it with the labels $a'$ and $b'$, where
\begin{equation}\label{eq:rule}
  a'=b'=a-1\quad\text{if }a=b\ge1,\qquad\qquad a'=a,\ b'=b\quad\text{otherwise.}
\end{equation}
In the first case we say that the cell has the \emph{level} $a$. The other cells have no level. See the left side of
Figure~\ref{fig:labels}. So a label never grows along its line, and in a cell of level $x$ the labels of both lines change
from $x$ to $x-1$. In particular, a line passes at most one cell of every level.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.62]
  \begin{scope}[shift={(-10.5,4.2)}]
    \draw[gray!60] (0,0) rectangle (1,1);
    \draw[->] (0.5,-0.7) -- (0.5,1.7);
    \draw[->] (1.7,0.5) -- (-0.7,0.5);
    \node[font=\scriptsize,right] at (0.5,-0.5) {$a$};
    \node[font=\scriptsize,right] at (0.5,1.4) {$a$};
    \node[font=\scriptsize,right] at (1.7,0.5) {$b$};
    \node[font=\scriptsize,left] at (-0.7,0.5) {$b$};
    \node[font=\scriptsize,anchor=west] at (2.6,0.5) {$a\ne b$ or $a=b=0$};
  \end{scope}
  \begin{scope}[shift={(-10.5,1)}]
    \draw[gray!60] (0,0) rectangle (1,1);
    \draw[->] (0.5,-0.7) -- (0.5,1.7);
    \draw[->] (1.7,0.5) -- (-0.7,0.5);
    \node[affopen] at (0.5,0.5) {};
    \node[font=\scriptsize,right] at (0.5,-0.5) {$x$};
    \node[font=\scriptsize,right] at (0.5,1.4) {$x-1$};
    \node[font=\scriptsize,right] at (1.7,0.5) {$x$};
    \node[font=\scriptsize,left] at (-0.7,0.5) {$x-1$};
    \node[font=\scriptsize,anchor=west] at (2.6,0.5) {level $x\ge2$};
  \end{scope}
  \begin{scope}[shift={(-10.5,-2.2)}]
    \draw[gray!60] (0,0) rectangle (1,1);
    \draw (0.5,-0.7) -- (0.5,0.5) -- (1.7,0.5);
    \draw[->,dotted] (0.5,0.5) -- (0.5,1.7);
    \draw[->,dotted] (0.5,0.5) -- (-0.7,0.5);
    \node[affdot] at (0.5,0.5) {};
    \node[font=\scriptsize,right] at (0.5,-0.5) {$1$};
    \node[font=\scriptsize,right] at (0.5,1.4) {$0$};
    \node[font=\scriptsize,right] at (1.7,0.5) {$1$};
    \node[font=\scriptsize,left] at (-0.7,0.5) {$0$};
    \node[font=\scriptsize,anchor=west] at (2.6,0.5) {level $1$};
  \end{scope}
  \fill[gray!14] (-2,-2) -- (0,-2) -- (0,0) -- (2,0) -- (2,2) -- (4,2) -- (4,4) -- (6,4) -- (6,-2) -- cycle;
  \draw[gray!45,very thin] (-2,-2) grid (6,6);
  \begin{scope}
    \clip (-2,-2) rectangle (6,6);
    \foreach \z in {-4,-2,0,2,4,6} {
      \draw[affone] (\z+0.5,\z+3.5) -- (\z+0.5,\z+1.5) -- (\z-1.5,\z+1.5);
      \draw[affone] (\z+1.5,\z) -- (\z+1.5,\z+0.5) -- (\z+2,\z+0.5);
      \draw[afftwo] (\z+0.5,\z) -- (\z+0.5,\z+1.5) -- (\z+2,\z+1.5);
    }
  \end{scope}
  \draw[affpath] (-2,-2) -- (0,-2) -- (0,0) -- (2,0) -- (2,2) -- (4,2) -- (4,4) -- (6,4) -- (6,6);
  \foreach \x/\y in {-0.5/-1.5, 1.5/0.5, 3.5/2.5, 5.5/4.5, -1.5/1.5, 0.5/3.5, 2.5/5.5} \node[affdot] at (\x,\y) {};
  \foreach \x/\y in {-1.5/-0.5, 0.5/1.5, 2.5/3.5, 4.5/5.5} \node[affopen] at (\x,\y) {};
  \foreach \z in {-2,0,2,4} {
    \node[font=\scriptsize] at (\z+0.82,\z-0.42) {$2$};
    \node[font=\scriptsize] at (\z+1.5,\z-0.42) {$1$};
    \node[font=\scriptsize] at (\z+2.24,\z+0.5) {$1$};
    \node[font=\scriptsize] at (\z+2.24,\z+1.5) {$2$};
  }
\end{tikzpicture}
\caption{Left: the rule for the labels. The line of the opener comes from below, the line of the closer from the right. Right:
the type with the period opener, opener, closer, closer and the labels $2,1,1,2$. Double lines have the label $2$, simple lines
the label $1$, and lines with the label $0$ are not drawn. White points are cells of level $2$, black points are cells of level
$1$, that is, arcs of the matching.}
\label{fig:labels}
\end{figure}

A \emph{labeling} $W$ of a type is a periodic function that gives every step a label in $\{1,2,3,\dots\}$. We let the line
of every step begin with the label of this step and apply \eqref{eq:rule} in all cells. This determines the labels
everywhere: with which labels the lines of $s$ and $t$ arrive in the cell $(s,t)$ depends only on the cells $(s,t')$ with
$s<t'<t$ and on the cells $(s',t)$ with $s<s'<t$. So we can treat the cells in the order of growing $t-s$. The labeling $W$
is called \emph{balanced} if among $L$ consecutive steps every label occurs on as many openers as closers.

\begin{lemma}\label{lem:zero}
Let $W$ be a balanced labeling. Then every line gets the label $0$ in some cell. The cells of level $1$ form a matching.
\end{lemma}

\begin{proof}
Since the labels on a line do not grow, every line has a final label, which it keeps from some cell on. If a line begins
with the label $l$ and has the final label $e$, then it passes exactly one cell of each of the levels
$l,l-1,\dots,e+1$, and no other cell that has a level. For $x\ge1$ let $A_x$ be the number of openers among $L$
consecutive steps whose label in $W$ is at least $x$. For the closers we get the same number, because $W$ is balanced. Let
$N_x$ be the number of cells of level $x$ up to translation. It is finite, since every line passes at most one such cell, and
every such cell lies on the line of one opener and on the line of one closer. So among $L$ consecutive steps the final label is
at least $x$ for exactly $A_x-N_x$ openers and for equally many closers. Hence every final label occurs on as many openers as
closers.

Suppose that the line of some opener $s$ has a final label $x\ge1$. Then there is a closer $t$ whose line has the final
label $x$, too. The same is true for the closers $t+mL$ with $m\in\ZZ$, and the number of cells that such a line passes
before it gets its final label does not depend on $m$. If $m$ is large, then both the line of $s$ and the line of $t+mL$
have passed many cells before they meet in the cell $(s,t+mL)$, so they arrive there with their final label $x$. But then
\eqref{eq:rule} changes the labels to $x-1$, a contradiction. So all lines of openers have the final label $0$, and hence
also all lines of closers.

Every line begins with a label that is at least $1$ and ends with the label $0$. So it passes exactly one cell of level
$1$, that is, every step belongs to exactly one such cell. The set of these cells is periodic, since $W$ is.
\end{proof}

We write $F_W$ for the matching that consists of the cells of level $1$. The right side of Figure~\ref{fig:labels} shows an
example with $L=4$. The steps $1,2,3,4$ are opener, opener, closer, closer and have the labels $2,1,1,2$. The lines of $2$ and
$3$ meet with the labels $1$ and $1$, so $(2,3)$ is an arc. The lines of $1$ and $4$ meet with the labels $2$ and $2$. After this
both have the label $1$, and the line of $1$ goes on until it meets the line of the closer $8$, which has lost one unit at its
meeting with the line of $5$. So the other arcs are $(1,8)$ and its translates. The arcs $(1,8)$ and $(5,12)$ form a
$2$-crossing.

\subsection{Chains and levels}

\begin{lemma}\label{lem:levels}
Let $W$ be a balanced labeling, let $S_x$ be the set of the cells of level $x$ for $x\ge1$, and let $F=F_W=S_1$. For every
place $c$ the number $\inc(F(c))$ is the largest $x$ for which $S_x(c)$ is not empty, and it is $0$ if there is no such $x$.
\end{lemma}

\begin{proof}
We fix $c$ and show two statements for every $x\ge1$.
\begin{enumerate}
\item[(a)] If $S_x(c)$ contains a chain of size $r\ge2$, then $S_{x+1}(c)$ contains a chain of size $r-1$.
\item[(b)] If $S_{x+1}(c)$ contains a chain of size $r-1\ge1$, then $S_x(c)$ contains a chain of size $r$.
\end{enumerate}
Let $h$ be the largest $x$ for which $S_x(c)$ is not empty. (If there is none, then $F(c)$ is empty.) By (b) the sets
$S_1(c),\dots,S_h(c)$ are not empty. Since $S_{h+1}(c)$ is empty, (a) shows $\inc(S_h(c))=1$. For $x<h$ the two
statements together give $\inc(S_x(c))=\inc(S_{x+1}(c))+1$. Hence $\inc(S_1(c))=h$, which is the claim.

\medskip
\emph{Proof of} (a). Let $(s,t)$ and $(s',t')$ be elements of $S_x(c)$ with $s<s'$ and $t<t'$. We show that there is a cell
$(q,h)$ of level $x+1$ with $s<q\le s'$ and $t\le h<t'$. It lies around $c$, because $q\le s'<c<t\le h$. If we do this for all
pairs of consecutive elements of a chain of size $r$, then the intervals for $q$ follow one another without overlap, and so
do the intervals for $h$. Hence the cells that we find form a chain of size $r-1$.

Suppose that there is no such cell $(q,h)$. The line of $s'$ arrives in the cell $(s',t')$ with the label $x$. Before this it
has passed the cells $(s',h)$ with $t\le h<t'$, and none of them has the level $x+1$. A label can become $x$ only in a cell of
level $x+1$. So the line of $s'$ has left all these cells with the label $x$, in particular the cell $(s',t)$. In the same
way, the line of $t$ arrives in the cell $(s,t)$ with the label $x$, and before this it has passed the cells $(q,t)$ with
$s<q\le s'$, none of which has the level $x+1$. So it has left the cell $(s',t)$ with the label $x$, too. But by
\eqref{eq:rule} two lines can leave a cell with the same label $x\ge1$ only if they have arrived there with the labels $x+1$
and $x+1$. So the cell $(s',t)$ has the level $x+1$, a contradiction.

\medskip
\emph{Proof of} (b). Let $(q_1,h_1),\dots,(q_{r-1},h_{r-1})$ be a chain in $S_{x+1}(c)$, in increasing order. The lines of
$q_l$ and $h_l$ leave the cell $(q_l,h_l)$ with the label $x\ge1$, and by Lemma~\ref{lem:zero} they get the label $0$ later.
So each of them passes a cell of level $x$ after the cell $(q_l,h_l)$. For the line of $q_l$ this is a cell $(q_l,h_l^*)$ with
$h_l^*>h_l$, and for the line of $h_l$ it is a cell $(q_l^*,h_l)$ with $q_l^*<q_l$.

We claim that for $1\le l\le r-2$ there is a cell $(q,h)$ of level $x$ with $q_l\le q<q_{l+1}$ and $h_l<h\le h_{l+1}$. Suppose
that there is none. Then the cell $(q_l,h_l^*)$ does not satisfy these conditions, and so $h_l^*>h_{l+1}$. Hence the line of
$q_l$ arrives in the cell $(q_l,h_{l+1})$ with the label $x$. The cell $(q_{l+1}^*,h_{l+1})$ does not satisfy the conditions
either, and so $q_{l+1}^*<q_l$. Hence the line of $h_{l+1}$ arrives in the cell $(q_l,h_{l+1})$ with the label $x$, too. So this
cell has the level $x$. But it satisfies the conditions, a contradiction.

We choose such a cell for every $l$ with $1\le l\le r-2$, put the cell $(q_1^*,h_1)$ before them and the cell
$(q_{r-1},h_{r-1}^*)$ after them. By the inequalities above this is a chain of size $r$ of cells of level $x$. Their first
entries are at most $q_{r-1}<c$ and their second entries are at least $h_1>c$. So they lie around $c$.
\end{proof}

\begin{corollary}\label{cor:largest}
The largest label of a balanced labeling $W$ is the largest $r$ for which $F_W$ has an $r$-crossing.
\end{corollary}

\begin{proof}
Let $h$ be the largest label of $W$. No cell has a level greater than $h$. A line that begins with the label $h$ ends with
the label $0$ and therefore passes a cell $(s,t)$ of level $h$. This cell lies around the places between $s$ and $t$. So the
claim follows from Lemma~\ref{lem:levels}.
\end{proof}

\subsection{From matchings to labels}

\begin{proposition}\label{prop:labels}
For every type the map $W\mapsto F_W$ is a bijection from the balanced labelings onto the matchings.
\end{proposition}

\begin{proof}
The rule \eqref{eq:rule} can be used backwards. The labels $a,b$ with which the lines arrive in a cell can be recovered from
the labels $a',b'$ with which they leave it, if we know in addition whether the cell has the level $1$:
\begin{equation}\label{eq:back}
  a=b=1\ \text{ if the level is }1,\qquad a=b=a'+1\ \text{ if }a'=b'\ge1,\qquad a=a',\ b=b'\ \text{ otherwise.}
\end{equation}
The level can be $1$ only if $a'=b'=0$. Under this condition \eqref{eq:back} always gives labels $a,b$ to which \eqref{eq:rule}
assigns the labels $a',b'$ and the level $1$ or not, as prescribed.

Let $F$ be a matching, and let $D$ be the largest length of its arcs. We construct labels on all lines, beginning at their
far ends. In the cells with $t-s>D$ all labels are $0$. Then we treat the cells $(s,t)$ with $t-s=D,D-1,\dots,1$, in the order
of falling $t-s$, by \eqref{eq:back}, where the cells of level $1$ have to be the arcs of $F$. When we come to the cell
$(s,t)$, we know with which labels the two lines leave it, because these are the labels with which they arrive in the next
cells on their ways, and for these cells the difference is larger. If $(s,t)$ is an arc of $F$, then both labels are $0$, as
required: in the backward direction a label $0$ can change only in an arc of $F$, and every line passes only one of them. After
this arc, still in the backward direction, the label is at least $1$. So we get a labeling $W$ from the labels at the beginnings
of the lines. It is periodic, since $F$ is.

By construction all labels satisfy \eqref{eq:rule}. In the forward direction, a line that begins with the label $l$ ends with
the label $0$ and passes exactly one cell of each of the levels $1,\dots,l$. So for every $x\ge1$ the number of openers among
$L$ consecutive steps whose label is at least $x$ is the number of cells of level $x$ up to translation, and the same holds
for the closers. Hence $W$ is balanced, and $F_W=F$ by construction.

Now let $F=F_W$ for a balanced labeling $W$. Every line has the label $0$ after its arc, so in the cells with $t-s>D$ all
labels are $0$. Therefore the construction gives back the labels that belong to $W$. So the two maps are inverse to each other.
\end{proof}

A type with $d$ openers in a period has $M_r(d)$ balanced labelings with labels in $\{1,\dots,r\}$. So by
Corollary~\ref{cor:largest} and Proposition~\ref{prop:labels} it has exactly $M_r(d)$ matchings without an $(r+1)$-crossing,
whatever the order of the openers and closers is.

\subsection{Relation to growth diagrams}

The rule \eqref{eq:rule} is Fomin's local rule for the Robinson-Schensted correspondence \cite{Fomin}, with labels on lines
instead of partitions at the corners of the grid. For a corner $c$ on the path or above it let $\Lambda_l(c)$ be the number of
openers to the left of $c$ whose lines have the label $l$ at the height of $c$. Then $(\Lambda_1(c),\Lambda_2(c),\dots)$ is a
partition, and when $c$ moves across a line with the label $l\ge1$, its $l$th part changes by one. For these partitions
\eqref{eq:rule} and \eqref{eq:back} are, up to a reflection of the picture, the backward and the forward rules in
\cite[Section 2]{Kratt}, Proposition~\ref{prop:labels} is a periodic version of \cite[Theorem 1]{Kratt}, and
Lemma~\ref{lem:levels} is a part of Greene's theorem \cite{Greene} in the form of \cite[Theorem 2]{Kratt}. In the finite case one
has to require that all $\Lambda(c)$ are partitions, and in the periodic case this condition disappears. The cells of level $1$,
$2$, $3$ and so on are the points in Viennot's geometric construction \cite{Viennot}, and labels on lines appear in
\cite{ViennotEdge}.

Closest to this section is the work of Huang and Zhang \cite{HZ}, who fill the whole diagram of an extended affine permutation
with labeled lines that follow the same rule. There the lines run through the whole plane, and the permutation is described by two
tabloids, a partition and an integer. Here a type has cells only on one side of the path. So every line comes to an end, the
labels on the path are enough, and they can be prescribed freely as long as they are balanced. Imamura, Mucciconi and Sasamoto
\cite{IMS} use shadow lines on a cylinder to study pairs of skew tableaux. Elizalde \cite{Elizalde} shows with cylindric growth
diagrams that the number of certain walks from a given point in a simplex does not depend on the order of the forward and the
backward steps, just as $M_r(d)$ above does not depend on the order of the openers and closers. Dobner \cite{Dobner} uses growth
diagrams for a bijection from the ordinary permutations that avoid both $d\cdots21(d+1)$ and $12\cdots(l+1)$ to pairs of
cylindric tableaux.

\section{The path of an affine permutation}\label{sec:path}

\subsection{Points and corners}

In this section and the next one we drop the second condition in \eqref{eq:affine}. Let $\eaff$ be the set of all bijections
$w:\ZZ\to\ZZ$ with $w(q+n)=w(q)+n$ for all $q$. We draw $w\in\eaff$ as the set of the points $(q,w(q))$. The point $(q,h)$ lies in
column $q$ and in row $h$. Every column and every row contains exactly one point of $w$, and the set of the points is
invariant under the translation by $(n,n)$. From now on, \emph{periodic} refers to this translation. The numbers $w(q)-q$ take
only finitely many values.

A \emph{corner} is a point $c=(q+\frac12,h+\frac12)$ with $q,h\in\ZZ$. Let $\NW(c)$ be the set of the points of $w$ in the
columns up to $q$ and in the rows above $h$, and let $\SE(c)$ be the set of the points of $w$ in the columns after $q$ and in
the rows up to $h$. Both sets are finite. A chain of points is a set of points in which the columns and the rows grow
together, as in Section~\ref{sec:labels}. Then
\begin{equation}\label{eq:corner}
  \text{$w$ contains $\pi(i,j)$ if and only if $\inc(\NW(c))\ge i$ and $\inc(\SE(c))\ge j$ for some corner $c$.}
\end{equation}
Indeed, an occurrence of $\pi(i,j)$ consists of a chain of $i$ points and of a chain of $j$ points that lie to the right of
all of them and below all of them, and then there is a corner between the two chains.

\subsection{The region and its extreme corners}

We fix $i\ge1$ and $w\in\eaff$. Let $Y$ be the set of all corners $c$ with $\inc(\NW(c))\ge i$. If a corner moves to the right
or downwards, then $\NW(c)$ can only become larger. So with every corner $Y$ contains all corners that are weakly to the right
of it and weakly below it. For $q\in\ZZ$ let $g(q)$ be the largest integer $h$ for which $(q+\frac12,h+\frac12)$ belongs to $Y$.
This number exists: with $c=(q+\frac12,h+\frac12)$, the set $\NW(c)$ contains the chain of the points $(q-en,w(q)-en)$ with
$0\le e<i$ if $h$ is small enough, and it is empty if $h$ is large enough. We have $g(q)\le g(q+1)$ and $g(q+n)=g(q)+n$.

Let $\dots<p_0<p_1<p_2<\cdots$ be all integers $q$ with $g(q-1)<g(q)$, and let
\[
  v_m=g(p_m)+1,\qquad\kappa_m=\bigl(p_m+\tfrac12,\ v_m-\tfrac12\bigr)\qquad(m\in\ZZ).
\]
Thus $g(q)=v_m-1$ for $p_m\le q<p_{m+1}$, we have $v_m<v_{m+1}$ for all $m$, and $Y$ consists of all corners that are weakly to
the right of and weakly below one of the corners $\kappa_m$. We call the columns $p_m$ and the rows $v_m$ \emph{special} and all
others \emph{ordinary}. If $a$ is the number of special columns among $n$ consecutive columns, then $a\ge1$,
$p_{m+a}=p_m+n$ and $v_{m+a}=v_m+n$.

\subsection{The path}

Let $\beta$ be the lattice path that runs from the lower left to the upper right and consists of the following steps, in this
order, for all $m\in\ZZ$:
\begin{equation}\label{eq:path}
\begin{aligned}
  &\text{to the right through the column $p_m$,}\\
  &\text{upwards through the row $v_m$,}\\
  &\text{to the right through the ordinary columns between $p_m$ and $p_{m+1}$,}\\
  &\text{upwards through the ordinary rows between $v_m$ and $v_{m+1}$.}
\end{aligned}
\end{equation}
Between the first two of these steps it is at the corner $\kappa_m$. The path is periodic, and it crosses every column and every
row exactly once. Figure~\ref{fig:path} shows an example.

\begin{figure}[ht]
\centering
\begin{tikzpicture}[scale=0.47]
  \fill[gray!20] (-2,-4) -- (-2,-3) -- (1,-3) -- (1,-2) -- (2,-2) -- (2,1) -- (5,1) -- (5,2) -- (6,2) -- (6,5) -- (9,5) -- (9,6)
    -- (10,6) -- (10,-4) -- cycle;
  \draw[gray!50,very thin] (-3,-4) grid (10,10);
  \draw[affone] (-2.5,1.5) -- (-2.5,-2.5) -- (-3,-2.5);
  \draw[affone] (-0.5,-2) -- (-0.5,-1.5) -- (0.5,-1.5);
  \draw[affone] (0.5,-1.5) -- (0.5,-0.5) -- (1,-0.5);
  \draw[affone] (-2.5,1.5) -- (1.5,1.5);
  \draw[affone] (1.5,1.5) -- (1.5,5.5) -- (5.5,5.5);
  \draw[affone] (3.5,2) -- (3.5,2.5) -- (4.5,2.5);
  \draw[affone] (4.5,2.5) -- (4.5,3.5) -- (5,3.5);
  \draw[affone] (5.5,5.5) -- (5.5,9.5) -- (9.5,9.5);
  \draw[affone] (7.5,6) -- (7.5,6.5) -- (8.5,6.5);
  \draw[affone] (8.5,6.5) -- (8.5,7.5) -- (9,7.5);
  \draw[affone] (9.5,9.5) -- (9.5,10);
  \draw[affone] (-3,-3.5) -- (-1.5,-3.5) -- (-1.5,-2);
  \draw[affone] (1,0.5) -- (2.5,0.5) -- (2.5,2);
  \draw[affone] (5,4.5) -- (6.5,4.5) -- (6.5,6);
  \draw[affone] (9,8.5) -- (10,8.5);
  \draw[afftwo] (-2.5,-3) -- (-2.5,-2.5) -- (-2,-2.5);
  \draw[afftwo] (0.5,-2) -- (0.5,-1.5) -- (1,-1.5);
  \draw[afftwo] (1.5,1) -- (1.5,1.5) -- (2,1.5);
  \draw[afftwo] (4.5,2) -- (4.5,2.5) -- (5,2.5);
  \draw[afftwo] (5.5,5) -- (5.5,5.5) -- (6,5.5);
  \draw[afftwo] (8.5,6) -- (8.5,6.5) -- (9,6.5);
  \draw[afftwo] (9.5,9) -- (9.5,9.5) -- (10,9.5);
  \draw[affpath] (-3,-4) -- (-3,-3) -- (-2,-3) -- (-2,-2) -- (1,-2) -- (1,1) -- (2,1) -- (2,2) -- (5,2) -- (5,5) -- (6,5)
    -- (6,6) -- (9,6) -- (9,9) -- (10,9) -- (10,10);
  \foreach \x/\y in {-2/-3, 1/-2, 2/1, 5/2, 6/5, 9/6, 10/9} \node[affcorner] at (\x,\y) {};
  \foreach \x/\y in {-2.5/1.5, -0.5/-1.5, 0.5/-0.5, 1.5/5.5, 3.5/2.5, 4.5/3.5, 5.5/9.5, 7.5/6.5, 8.5/7.5}
    \node[affdot] at (\x,\y) {};
  \foreach \x/\y in {-1.5/-3.5, 2.5/0.5, 6.5/4.5} \node[affopen] at (\x,\y) {};
  \foreach \x/\y in {-2/0, -1/2, 0/1, 1/0, 2/0, 3/2, 4/1, 5/0, 6/0, 7/2, 8/1, 9/0, 10/0} {
    \node[font=\scriptsize] at (\x-0.5,-4.6) {$\y$};
    \node[font=\tiny,gray] at (\x-0.5,-5.5) {$\x$};
  }
  \foreach \x/\y in {-3/2, -2/0, -1/0, 0/1, 1/2, 2/0, 3/0, 4/1, 5/2, 6/0, 7/0, 8/1, 9/2, 10/0} {
    \node[font=\scriptsize] at (-3.6,\x-0.5) {$\y$};
    \node[font=\tiny,gray] at (-4.6,\x-0.5) {$\x$};
  }
  \node[anchor=west,font=\scriptsize] at (10.1,-4.6) {color};
  \node[anchor=west,font=\scriptsize,gray] at (10.1,-5.5) {column};
  \node[anchor=west,rotate=90,font=\scriptsize] at (-3.6,10.2) {color};
  \node[anchor=west,rotate=90,font=\scriptsize,gray] at (-4.6,10.2) {row};
  \node at (4.5,4.4) {$\beta$};
  \node at (7.5,0) {$Y$};
\end{tikzpicture}
\caption{The affine permutation $w=[0,6,1,3]$ of period $4$ and its path $\beta$ for $i=2$. The set $Y$ consists of the corners in
the gray region and on its border, and the black squares are its extreme corners $\kappa_m$. The black points are outer, the white
points are inner. Every point is joined to the steps of the path through its column and through its row. Double lines have the
label $2$, simple lines have the label $1$. The colors are defined in Section~\ref{sec:bijection}.}
\label{fig:path}
\end{figure}

\begin{lemma}\label{lem:border}
\begin{enumerate}
\item[(a)] The corners $\kappa_m$ are the only corners on $\beta$ that belong to $Y$.
\item[(b)] For every corner $c\notin Y$ there is a corner $c'\notin Y$ on $\beta$ with $\NW(c)\subseteq\NW(c')$.
\end{enumerate}
\end{lemma}

\begin{proof}
(a) A corner on $\beta$ after $\kappa_m$ and before $\kappa_{m+1}$ is of the form $(q+\frac12,h+\frac12)$ with
$p_m\le q<p_{m+1}$ and $h\ge v_m$. Since $g(q)=v_m-1<h$, it does not belong to $Y$.

(b) Let $c=(q+\frac12,h+\frac12)$. Then $g(q)<h$. Let $q'$ be the largest integer with $g(q')<h$. Then $q'\ge q$ and
$g(q')<h\le g(q'+1)$. So $q'+1=p_{m+1}$ for some $m$, and $v_m-1<h\le v_{m+1}-1$. This shows that the corner
$c'=(q'+\frac12,h+\frac12)$ lies on $\beta$, namely on the last part of \eqref{eq:path} or at one of its ends. It does not
belong to $Y$, because $g(q')<h$, and it is weakly to the right of $c$ at the same height.
\end{proof}

\subsection{Outer and inner points}

The path crosses the column and the row of every point $(q,h)$ of $w$. We call the point \emph{outer} if $\beta$ crosses the
column $q$ before the row $h$, and \emph{inner} if $\beta$ crosses the row $h$ before the column $q$. So the outer points lie
above the path and the inner points lie below it.

We number the steps of $\beta$ through all those columns and rows that contain outer points, in the order of the path, and we
call the columns openers and the rows closers. In a period there are as many openers as closers. Thus we get a type, and the
outer points, as pairs of a column and a row, form a matching $\Fout$ of this type. Every corner $c$ on $\beta$ determines a
place of the type, and every place comes from at least one corner. We write $\Fout(c)$ for the set of the arcs around this
place. It consists of the points whose column is crossed before $c$ and whose row is crossed after $c$. Hence
\begin{equation}\label{eq:NW}
  \Fout(c)=\NW(c)\quad\text{for every corner $c$ on $\beta$.}
\end{equation}
Since the path crosses the columns in increasing order and the rows in increasing order, the word chain has the same meaning on
both sides.

For the inner points we exchange the roles. The rows with inner points are the openers, the columns with inner points are the
closers, and the inner points, as pairs of a row and a column, form a matching $\Fin$ of this type. (The pictures of
Section~\ref{sec:labels} have to be reflected in a diagonal line. If there are no inner points, then $\Fin$ and its labeling
$\Win$ below are empty.) For a corner $c$ on $\beta$ the arcs around $c$ are now the points whose row is crossed before $c$ and
whose column is crossed after $c$. Hence
\begin{equation}\label{eq:SE}
  \Fin(c)=\SE(c)\quad\text{for every corner $c$ on $\beta$.}
\end{equation}

By Proposition~\ref{prop:labels} there are unique balanced labelings $\Wout$ and $\Win$ to which the matchings $\Fout$ and
$\Fin$ belong. So every column and every row has a label in one of the two labelings.

\begin{proposition}\label{prop:path}
\begin{enumerate}
\item[(a)] All special columns and rows contain outer points, and they have the label $i$ in $\Wout$. All other labels in $\Wout$
are at most $i-1$.
\item[(b)] Let $j\ge1$. Then $w$ avoids $\pi(i,j)$ if and only if all labels in $\Win$ are at most $j-1$.
\end{enumerate}
\end{proposition}

\begin{proof}
(a) Let $c$ be the corner on $\beta$ just before $\kappa_m$. By Lemma~\ref{lem:border} we have $\kappa_m\in Y$ and $c\notin Y$, so
$\NW(\kappa_m)\ne\NW(c)$. These two sets can differ only in the point in the column $p_m$. So this point belongs to
$\NW(\kappa_m)$, and by \eqref{eq:NW} it is outer. In the same way we compare $\kappa_m$ with the corner just after it and see
that the point in the row $v_m$ is outer. So the column $p_m$ is an opener and the row $v_m$ is a closer in the type of $\Fout$, and
the closer follows directly after the opener. Hence $(p_m,v_m)$ is a cell of this type, and it is the first cell on the line of
$p_m$ and on the line of $v_m$. We call these cells special, too.

Consider a cell $(q,h)$ of this type that is not special. We claim that its level is at most $i-1$, if it has a level. (For
$i=1$ this says that it has no level.) On $\beta$ there is a corner $c\notin Y$ after the step through $q$ and before the step
through $h$. For otherwise all corners between these two steps are of the form $\kappa_l$. Since two consecutive corners on
$\beta$ are never both of this form, there is only one corner between the two steps, and it is some $\kappa_l$. But then
$q=p_l$ and $h=v_l$. So there is such a corner $c$, and \eqref{eq:NW} gives $\inc(\Fout(c))=\inc(\NW(c))\le i-1$. The cell
$(q,h)$ lies around $c$, so the claim follows from Lemma~\ref{lem:levels}.

On the other hand, $\inc(\Fout(\kappa_m))=\inc(\NW(\kappa_m))\ge i$. So Lemma~\ref{lem:levels} says that a cell around $\kappa_m$
has a level $x\ge i$. By what we have just seen, this cell is special, and $(p_m,v_m)$ is the only special cell around
$\kappa_m$. Since it is the first cell on both lines, the labels of $p_m$ and $v_m$ in $\Wout$ are equal to $x$. If $x>i$, then the
line of $p_m$ would later pass a cell of level $x-1\ge i$. That cell would not be special, which contradicts the claim. So
$x=i$. Finally, if an ordinary column or row had a label $\ge i$ in $\Wout$, then its line would pass a cell of level $i$. This
cell would not be special, since it lies in an ordinary column or row, and again we have a contradiction.

(b) By \eqref{eq:corner}, $w$ avoids $\pi(i,j)$ if and only if $\inc(\SE(c))\le j-1$ for all $c\in Y$. Every corner in $Y$ is weakly
to the right of and weakly below some $\kappa_m$, and then $\SE(c)\subseteq\SE(\kappa_m)$. So by \eqref{eq:SE} the condition is that
$\inc(\Fin(\kappa_m))\le j-1$ for all $m$. We show that this holds if and only if $\inc(\Fin(c))\le j-1$ for all corners $c$ on
$\beta$, that is, if and only if $\Fin$ has no $j$-crossing. By Corollary~\ref{cor:largest} this proves (b).

Let $c$ be a corner on $\beta$ that lies between $\kappa_m$ and $\kappa_{m+1}$. By (a) the special columns and rows contain no inner
points. So by \eqref{eq:path} the steps between $\kappa_m$ and $\kappa_{m+1}$ that belong to the type of $\Fin$ are first some
closers (columns) and then some openers (rows). If there is no opener between $\kappa_m$ and $c$, then an arc that begins
before $c$ and ends after $c$ also begins before $\kappa_m$ and ends after $\kappa_m$. So $\Fin(c)\subseteq\Fin(\kappa_m)$. Otherwise
there is no closer between $c$ and $\kappa_{m+1}$, and in the same way we get $\Fin(c)\subseteq\Fin(\kappa_{m+1})$. In both cases
$\inc(\Fin(c))\le j-1$ if this is true for all $\kappa_m$.
\end{proof}

In the example of Figure~\ref{fig:path} the special columns in one period are $1$ and $2$, with the special rows $-1$ and $2$. The
path crosses, in this order, the column $1$, the rows $-1$, $0$, $1$, the column $2$, the row $2$ and the columns $3$, $4$. The
inner points are $(3,1)$ and its translates. The matching $\Fin$ has no $2$-crossing, so all labels in $\Win$ are $1$, and by
Proposition~\ref{prop:path}(b) the affine permutation $[0,6,1,3]$ avoids $3412=\pi(2,2)$.

\section{The bijection}\label{sec:bijection}

\subsection{Colors}

Let $i\ge1$ and $w\in\eaff$. With the notation of Section~\ref{sec:path} we give every column and every row a \emph{color} in
$\{0,1,2,\dots\}$.
\begin{enumerate}
\item[(i)] The special columns and rows get the color $0$.
\item[(ii)] An ordinary column or row that contains an outer point gets its label in $\Wout$ as its color. By
Proposition~\ref{prop:path}(a) this is one of the numbers $1,\dots,i-1$.
\item[(iii)] A column or row that contains an inner point gets the color $i-1+x$, where $x\ge1$ is its label in $\Win$.
\end{enumerate}
Let $A(q)$ be the color of the column $q$, let $B(h)$ be the color of the row $h$, and let $s(p_m)=v_m$ for all $m\in\ZZ$. The
functions $A$ and $B$ have the period $n$. Since $\Wout$ and $\Win$ are balanced, and since there are as many special columns as
special rows in a period, every color occurs equally often among $A(1),\dots,A(n)$ and among $B(1),\dots,B(n)$.

Let $\XX$ be the set of all triples $(A,B,s)$ with the following properties. $A$ and $B$ are functions from $\ZZ$ to
$\{0,1,2,\dots\}$ with period $n$, the words $A(1)\cdots A(n)$ and $B(1)\cdots B(n)$ have the same content, and the letter $0$
occurs in them. Moreover, $s$ is an increasing bijection from $\{q:A(q)=0\}$ to $\{h:B(h)=0\}$ with $s(q+n)=s(q)+n$.

\begin{proposition}\label{prop:colors}
Let $i\ge1$. The map $\Psi_i:\eaff\to\XX$ that sends $w$ to the triple $(A,B,s)$ defined above is a bijection. For every
$j\ge1$, $w$ avoids $\pi(i,j)$ if and only if all colors of $w$ are at most $i+j-2$.
\end{proposition}

\begin{proof}
The last statement follows from Proposition~\ref{prop:path}(b), because the colors in (i) and (ii) are at most $i-1\le i+j-2$, and
those in (iii) are at most $i+j-2$ if and only if the labels in $\Win$ are at most $j-1$.

\medskip
\emph{The inverse map.} Let $(A,B,s)\in\XX$. Let $\dots<p_0<p_1<p_2<\cdots$ be the integers $q$ with $A(q)=0$, and put
$v_m=s(p_m)$. We call these columns $p_m$ and rows $v_m$ special and define a path $\beta$ by \eqref{eq:path}. It is periodic and
crosses every column and every row exactly once.

First we take the steps of $\beta$ through all columns and rows whose color is at most $i-1$. We call the columns openers and the
rows closers, and we give a step with the color $0$ the label $i$ and every other step its color as the label. This is a
balanced labeling of a type. By Lemma~\ref{lem:zero} it defines a matching $F$. Then we take the steps through all columns and
rows whose color is at least $i$. We call the rows openers and the columns closers, and we give a step with the color $y$ the
label $y-i+1$. This labeling is balanced, too, and it defines a matching $F'$, which is empty if there is no color $\ge i$. The
arcs of $F$ are pairs $(q,h)$ of a column and a row, and the arcs of $F'$ are pairs $(h,q)$ of a row and a column. All these
points $(q,h)$ together form the diagram of some $w\in\eaff$, because they form a periodic set with exactly one element in every
column and in every row. The path crosses the column of a point in $F$ before its row, and the row of a point in $F'$ before its
column.

\medskip
\emph{The map $\Psi_i$ sends this $w$ to $(A,B,s)$.} For a corner $c$ on $\beta$ the set $\NW(c)$ consists of the points whose
column is crossed before $c$ and whose row is crossed after $c$. These points belong to $F$, so $\NW(c)=F(c)$. In the type of $F$ the
steps through $p_m$ and $v_m$ follow one another. So $(p_m,v_m)$ is the first cell on both lines, both lines arrive there with the
label $i$, and the cell has the level $i$. After it they have the label $i-1$. All other lines have labels at most
$i-1$. So the cells $(p_m,v_m)$ are the only cells of level $i$, and no cell has a higher level. The cell $(p_m,v_m)$ lies around the
corner $\kappa_m=(p_m+\frac12,v_m-\frac12)$ and around no other corner on $\beta$. By Lemma~\ref{lem:levels} we get
$\inc(\NW(\kappa_m))=i$ for all $m$ and $\inc(\NW(c))\le i-1$ for all other corners $c$ on $\beta$.

Let $Y'$ be the set of all corners that are weakly to the right of and weakly below one of the corners $\kappa_m$, and let $Y$ be the
set of all corners $c$ with $\inc(\NW(c))\ge i$, as in Section~\ref{sec:path}. We have $\kappa_m\in Y$ and hence $Y'\subseteq Y$. The
proof of Lemma~\ref{lem:border} uses only the shape of the region and the definition \eqref{eq:path} of the path, so it holds for
$Y'$, too. If $c\notin Y'$, then by part (b) of the lemma there is a corner $c'\notin Y'$ on $\beta$ with
$\NW(c)\subseteq\NW(c')$. This corner is not one of the $\kappa_m$, so $\inc(\NW(c))\le\inc(\NW(c'))\le i-1$ and $c\notin Y$. Hence
$Y=Y'$. Therefore the extreme corners of $Y$ are the corners $\kappa_m$, the special columns and rows of $w$ are the $p_m$ and the $v_m$,
and $\beta$ is the path of $w$. The outer points of $w$ are those in $F$ and the inner points are those in $F'$. By
Proposition~\ref{prop:labels} the labelings $\Wout$ and $\Win$ are the ones from which we have started. So $\Psi_i(w)=(A,B,s)$.

\medskip
\emph{The construction gives $w$ back.} Let $w\in\eaff$ and $(A,B,s)=\Psi_i(w)$. Then the path $\beta$ in the construction is the path
of $w$. By Proposition~\ref{prop:path}(a) the labeling that defines $F$ is $\Wout$, and the labeling that defines $F'$ is $\Win$.
So $F=\Fout$, $F'=\Fin$, and the construction yields $w$.
\end{proof}

\subsection{Proof of \texorpdfstring{Theorem~\ref{thm:main}}{the theorem}}

For $w\in\eaff$ let $\tau w\in\eaff$ be the bijection with $(\tau w)(q)=w(q)+1$. Its diagram is the diagram of $w$, moved up by
one row. So if $\Psi_i(w)=(A,B,s)$, then $\Psi_i(\tau w)=(A,B',s')$ with $B'(h)=B(h-1)$ and $s'(q)=s(q)+1$. We consider the
orbits of the group $\{\tau^e:e\in\ZZ\}$ on $\eaff$ and choose one element from every orbit in two ways.

First, the sum of $w(q)-q$ over $q=1,\dots,n$ is divisible by $n$, because the numbers $w(1),\dots,w(n)$ belong to different
classes modulo $n$, and $\tau$ increases it by $n$. So every orbit contains exactly one element for which the sum is $0$, that is,
exactly one affine permutation. Secondly, let $p$ be the smallest positive special column of $w$. This column is the same for all
elements of an orbit, and $\tau$ increases $s(p)$ by $1$. So every orbit contains exactly one element with $s(p)=n$.

For an affine permutation $w$ let $w'$ be the element with $s'(p)=n$ in its orbit, let $\Psi_i(w')=(A,B,s')$, and let
$\Phi_i(w)=(U,V)$ with $U=A(1)A(2)\cdots A(n)$ and $V=B(1)B(2)\cdots B(n)$. The words $U$ and $V$ have the same content, and the
last letter of $V$ is $B(n)=B(s'(p))=0$. So $\Phi_i(w)\in\WW$.

Conversely, let $(U,V)\in\WW$. This pair determines the functions $A$ and $B$ with period $n$. Let $p$ be the position of the first
letter $0$ in $U$. Since the sets $\{q:A(q)=0\}$ and $\{h:B(h)=0\}$ have the same number of elements in a period, there is
exactly one increasing bijection $s'$ between them with $s'(q+n)=s'(q)+n$ and $s'(p)=n$. So by Proposition~\ref{prop:colors} there
is exactly one $w'\in\eaff$ with $s'(p)=n$ to which the words $U$ and $V$ belong, and there is exactly one affine permutation in its
orbit. This shows that $\Phi_i$ is a bijection. Finally, $w$ avoids $\pi(i,j)$ if and only if $w'$ does, and by
Proposition~\ref{prop:colors} this is the case if and only if no letter of $U$ and $V$ is greater than $i+j-2$. \qed

\medskip
In terms of $w$ itself, $U$ lists the colors of the columns $1,\dots,n$, and $V$ lists the colors of the rows
$s(p)-n+1,\dots,s(p)$, where $p$ is the smallest positive special column.

\subsection{Examples}

For $w=[0,6,1,3]$ and $i=2$, the example of Figure~\ref{fig:path}, the smallest positive special column is $1$, and $s(1)=-1$. So we
read the colors of the columns $1,2,3,4$ and of the rows $-4,-3,-2,-1$ and find $\Phi_2([0,6,1,3])=(0021,1200)$. The same pair of
words is $\Phi_1([1,4,2,3])$ and $\Phi_3([0,7,2,1])$. Since its largest letter is $2$, the affine permutation $[0,6,1,3]$ avoids
$3412=\pi(2,2)$, $[1,4,2,3]$ avoids $4123=\pi(1,3)$, and $[0,7,2,1]$ avoids $2341=\pi(3,1)$.

Table~\ref{tab:two} shows the bijections for $n=2$ and words with the letters $0,1,2$. One can check it by hand. The affine
permutations of period $2$ are $[a,3-a]$ with $a\in\ZZ$, and the five in the table avoid each of the patterns $4123$, $3412$ and
$2341$, because an affine permutation of period $2$ avoids $\pi(i,j)$ if and only if its length, see Section~\ref{sec:length}, is
at most $i+j-2$. For $n=3$ the three patterns are avoided by different sets of affine permutations.

\begin{table}[ht]
\centering
\begin{tabular}{ccccc}
\toprule
$U$ & $V$ & $\Phi_1^{-1}(U,V)$ & $\Phi_2^{-1}(U,V)$ & $\Phi_3^{-1}(U,V)$\\
\midrule
$00$ & $00$ & $[1,2]$ & $[1,2]$ & $[1,2]$\\
$01$ & $10$ & $[2,1]$ & $[2,1]$ & $[3,0]$\\
$10$ & $10$ & $[0,3]$ & $[0,3]$ & $[-1,4]$\\
$02$ & $20$ & $[3,0]$ & $[3,0]$ & $[2,1]$\\
$20$ & $20$ & $[-1,4]$ & $[-1,4]$ & $[0,3]$\\
\bottomrule
\end{tabular}
\caption{The bijections for $n=2$ and $k=3$.}
\label{tab:two}
\end{table}

\section{Remarks and questions}\label{sec:remarks}

\subsection{Special cases}

Let $i=1$. By Proposition~\ref{prop:path}(a) all labels in $\Wout$ are equal to $1$ and belong to special columns and rows. So the
outer points are the points $(p_m,v_m)$. They are the left-to-right maxima of $w$, that is, the points with no other point on
their upper left. For $j=1$ the affine permutations that avoid $\pi(i,1)=23\cdots(i+1)1$ are those without inner points.

If $w$ avoids $3412=\pi(2,2)$, then all labels in $\Win$ are $1$, and the labels in $\Wout$ are $2$ for the special steps and $1$
for the others. After the special cells all labels are $1$. A matching in which all labels are $1$ is found by the rule for
parentheses: every closer belongs to the last opener before it that is still free. So for this pattern the bijection can be
described without labels.

\subsection{Refinements and walks}

For $w\in\aff$ and $i\ge1$ let $a_l$ be the number of letters $l$ in the first word of $\Phi_i(w)$. For given numbers $a_0\ge1$
and $a_1,a_2,\dots\ge0$ with the sum $n$ there are, for every $i$, exactly
$\frac{a_0}n\bigl(n!/(a_0!\,a_1!\,a_2!\cdots)\bigr)^2$ elements of $\aff$ with these numbers, because among the words with this
content the fraction $a_0/n$ ends with the letter $0$. The number $a_0$ is the number of special columns in a period. So among
the affine permutations that avoid $\pi(i,j)$ there are
\begin{equation}\label{eq:refined}
  \binom n{a}\binom{n-1}{a-1}M_{k-1}(n-a)\qquad(k=i+j-1\ge2)
\end{equation}
with exactly $a$ special columns in a period. For $i=1$ this is the distribution of the number of left-to-right maxima in a
period, and for $312$ it is $\binom na\binom{n-1}{a-1}$. The refinement in \cite[Theorem 4.2]{EKS} is a different one:
$\binom{2n-a-1}{n-1}$ of the affine permutations that avoid $312$ have exactly $a$ places in a period at which all earlier values
are smaller than all later ones.

Let $e_0,\dots,e_{k-1}$ be the unit vectors in $\ZZ^k$, and join every $x\in\ZZ^k$ whose coordinates have the sum $0$ to
$x+e_0,\dots,x+e_{k-1}$. For $k=3$ this graph is the honeycomb lattice, for $k=4$ the diamond lattice. The pairs $(U,V)$ in $\WW$
with the letters $0,\dots,k-1$ correspond to the walks from the origin to $e_0$ with the steps
$+e_{U_1},-e_{V_1},+e_{U_2},-e_{V_2},\dots,-e_{V_{n-1}},+e_{U_n}$. So $f_n^{\pi(i,j)}$ is the number of walks with $2n-1$ steps
from a vertex to a given neighbor. For $k=3$ this is the sequence A087457 in the OEIS \cite{OEIS}, as Crites noticed.

\subsection{Other bijections}\label{sec:length}

If $i+j=i'+j'$, then $\Phi_{i'}^{-1}\Phi_i$ maps the affine permutations that avoid $\pi(i,j)$ bijectively to those that avoid
$\pi(i',j')$. It would be interesting to have a direct description without labels, for example by moves that replace the
occurrences of one pattern by occurrences of another one, as in \cite{BWX}. Such a bijection cannot preserve the length in the
Coxeter group $\aff$, which is the number of pairs $q<q'$ with $1\le q\le n$ and $w(q)>w(q')$. Already for $n=3$ the numbers of
elements of length $0,1,2,3,4,5$ are $1,3,6,6,9,6$ for the pattern $4123$ and $1,3,6,9,6,6$ for the pattern $3412$.

We do not know how $\Phi_i$ is related to the affine Robinson-Schensted correspondence of Shi \cite{Shi}. In the form of Chmutov,
Pylyavskyy and Yudovina \cite{CPY} it describes the elements of $\eaff$ by pairs of tabloids of the same shape, a partition of $n$,
together with a vector of integers. The pairs $(U,V)$ in Theorem~\ref{thm:main} are pairs of tabloids, too, where the row number
$l$ contains the positions of the letter $l$. Here there is no vector, but the lengths $a_0,a_1,\dots$ of the rows can be any
nonnegative integers with the sum $n$ and $a_0\ge1$.

\subsection{Other patterns}\label{sec:other}

If a pattern is a direct sum of shorter patterns, then an affine permutation avoids it if and only if it avoids one of the
summands, because occurrences of the summands can be moved by translations until they are in the right position, see the
proof of \cite[Lemma 5]{Crites}. So the interesting patterns are those that avoid $321$ and are not direct sums. The patterns
$\pi(i,j)$ are exactly those among them that are skew sums, that is, words $uv$ in which every entry of $u$ is larger than every
entry of $v$, because then $u$ and $v$ have to be increasing. For length $4$ the others are $3142$ and $2413$. For length $5$
there are ten others. For two of them, $31524$ and $24153$, the method of Madras and Troyka reduces the problem to ordinary
permutations. The other eight form two classes under the symmetries $w\mapsto w^{-1}$ and rotation of the diagram by $180$
degrees, $\{23514,25134,31452,41253\}$ and $\{24513,34152,35124,41523\}$. A computer search gives the numbers $1,5,31,221,1731$
for the first class and $1,5,34,281,2626$ for the second class for $n=1,2,3,4,5$. We do not know a formula for either of them.

\section{Programs}\label{sec:programs}

Two programs accompany this paper as ancillary files. They are written in Python, need no other packages, run for less than a
minute each, use only exact arithmetic and share no code.

The program \file{verify.py} finds all affine permutations of period $n$ that avoid $\pi(i,j)$ by a search that uses only the
definition, for $i+j=2,3,4,5,6$ and $n$ up to $5,6,4,4,3$. The search is complete, because if $w$ avoids $\pi(i,j)$ and $k=i+j-1$,
then the numbers $w(q)-q$ differ by less than $kn$. To see this, suppose that $w(q)-q\ge w(q')-q'+kn$. Let $f$ be the smallest
integer with $q'+fn>q+(i-1)n$. The numbers $q$ and $q'$ belong to different classes modulo $n$, so $q'+fn<q+in$. Hence
$w(q')+(f+j-1)n<w(q')-q'+q+(i+j-1)n\le w(q)$, and the points $(q+en,w(q)+en)$ with $0\le e<i$ and the points
$(q'+(f+e)n,w(q')+(f+e)n)$ with $0\le e<j$ form an occurrence of $\pi(i,j)$. The program computes $\Phi_i(w)$ for all affine
permutations $w$ that it finds. It checks that every pair of words in Theorem~\ref{thm:main} occurs exactly once and that the
inverse construction gives $w$ back, and it tests Lemma~\ref{lem:levels}, Proposition~\ref{prop:path}(a) and \eqref{eq:refined} on
the way.

The program \file{second\_check.py} builds the matchings from the labels in another way, with partitions and Fomin's growth
diagrams, and the affine permutations from all pairs of words for nine patterns, among them all $11723$ that avoid $3412$ for
$n=6$. It also checks the tables, formula \eqref{eq:Gessel} for $k\le4$, the examples in the figures and the numbers in
Section~\ref{sec:remarks}. A comment in it explains why the search in Section~\ref{sec:other} is complete. No computation is used
in the proofs.

\subsection*{Acknowledgments}
The proofs, the programs and the text were made with generative AI tools under the author's direction. The author takes
full responsibility for the contents.

\end{document}